\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{geometry}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\title{Exact M\"obius Inversion and Cycle-Length Partition Identities\\for Primitive Necklaces and Lyndon Words}
\author{Jaden Wong}
\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
Let $k \ge 0$ and $n \ge 1$ be integers, and consider the finite set $\Sigma_k^n$ of all $k^n$ words of length $n$ over the alphabet $\Sigma_k = \{0, 1, \dots, k - 1\}$ equipped with the cyclic left-rotation action $\rho(w)(i) = w((i + 1) \bmod n)$. We give a complete, self-contained, and Lean~4.37.1 machine-verified treatment (with zero external dependencies and no Mathlib) of the exact structural and enumerative theory of minimal periods, primitive words, necklaces, and Lyndon words. Starting from cyclic rotation and minimal period $p(w)$, we prove the exact period-divisibility theorem ($\rho^m(w) = w \iff p(w) \mid m$), its divisibility corollary $p(w) \mid n$, the greatest-common-divisor closure of periods, and the exact orbit-size theorem stating that every rotation orbit has cardinality $p(w)$. Defining necklaces as rotation equivalence classes and Lyndon words as words strictly lexicographically smaller than all their nontrivial cyclic rotations, we prove that a word is Lyndon if and only if it is both primitive and lexicographically minimal in its orbit, establishing a canonical bijection between primitive necklaces and Lyndon words. Partitioning all $k^n$ words by minimal period yields the cycle-length partition identity
\[
  \sum_{d \mid n} d \, L_k(d) = k^n
\]
and the necklace--Lyndon decomposition $N_k(n) = \sum_{d \mid n} L_k(d)$. Defining the M\"obius function $\mu$ from first principles via least prime factors, we prove its multiplicativity, the divisor-sum identity $\sum_{d \mid n} \mu(d) = [n = 1]$, and general M\"obius inversion, yielding the Moreau--Witt counting formula
\[
  n \, L_k(n) = \sum_{d \mid n} \mu(n / d) \, k^d
\]
together with the divisibility corollary $n \mid \sum_{d \mid n} \mu(n / d) \, k^d$. Finally, defining Euler's totient $\varphi(n) = |\{r \in \{0,\dots,n-1\} : \gcd(r,n) = 1\}|$ from first principles, we establish the Burnside--MacMahon necklace formula
\[
  n \, N_k(n) = \sum_{d \mid n} \varphi(n / d) \, k^d.
\]
Every definition, lemma, and theorem is formally verified in Lean~4.37.1 with zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and only the standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
\end{abstract}

\section{Introduction}

The cyclic action of the finite cyclic group $\mathbb{Z}/n\mathbb{Z}$ on the word set $\Sigma_k^n$ of length $n$ over an alphabet of size $k$ lies at the intersection of enumerative combinatorics, combinatorics on words, and the theory of free Lie algebras \cite{Lyndon1954,Lothaire1983,Reutenauer1993}. Equivalence classes under cyclic rotation are called \emph{necklaces}, and orbits of full size $n$ are \emph{primitive necklaces}. Selecting the lexicographically smallest representative from each primitive orbit yields the \emph{Lyndon words}, introduced by Lyndon \cite{Lyndon1954} to construct bases for free Lie algebras.

Classical accounts establish the exact counting formulas
\[
  L_k(n) = \frac{1}{n} \sum_{d \mid n} \mu(n / d) \, k^d
  \qquad\text{and}\qquad
  N_k(n) = \frac{1}{n} \sum_{d \mid n} \varphi(n / d) \, k^d
\]
using group actions, P\'olya--Burnside enumeration, and arithmetic inversion. In this paper, we assemble a completely self-contained, elementary, and fully machine-checked development in Lean~4.37.1 \emph{without} Mathlib or any external library. Every ingredient---decidable word equality and lexicographic order, the least prime factor function, the M\"obius function $\mu$, its multiplicativity, general M\"obius inversion, Euler's totient $\varphi$, list permutation invariance of finite sums, and the double-counting proof of Burnside's formula---is constructed directly from Lean~4 core.

The standalone formalization resides in \texttt{anc/Paper13.lean} inside namespace \texttt{HexagonPapers.Paper13}, builds cleanly with \texttt{lake build}, and passes a complete axiom audit via \texttt{\#print axioms}.

\section{Words, Cyclic Rotation, and Minimal Period}

For integers $k, n \ge 0$, we model a word of length $n$ over the alphabet $\mathrm{Fin}\,k$ as a function $w : \mathrm{Fin}\,n \to \mathrm{Fin}\,k$.

\begin{definition}[Cyclic rotation]
For $m \in \mathbb{N}$ and $w : \mathrm{Fin}\,n \to \mathrm{Fin}\,k$, define the $m$-fold cyclic left rotation $\rho^m(w) : \mathrm{Fin}\,n \to \mathrm{Fin}\,k$ by
\[
  \rho^m(w)(i) = w\bigl((i + m) \bmod n\bigr),
\]
and write $\rho(w) = \rho^1(w)$.
\end{definition}

Direct modular arithmetic yields the cyclic group-action identities $\rho^0(w) = w$, $\rho^{a+b}(w) = \rho^a(\rho^b(w))$, $\rho^a(\rho^b(w)) = \rho^b(\rho^a(w))$, $\rho^n(w) = w$, $\rho^{m \bmod n}(w) = \rho^m(w)$, and injectivity: $\rho^r(u) = \rho^r(v) \iff u = v$.

\begin{definition}[Minimal period]
For $w : \mathrm{Fin}\,n \to \mathrm{Fin}\,k$ with $n \ge 1$, the \emph{minimal period} $p(w)$ is the smallest positive integer $p \in \{1, \dots, n\}$ such that $\rho^p(w) = w$ (and $p(w) = 0$ if $n = 0$).
\end{definition}

\begin{theorem}[Exact period-divisibility theorem]
\label{thm:period-dvd}
For any word $w$ of positive length $n$ and any $m \in \mathbb{N}$,
\[
  \rho^m(w) = w \iff p(w) \mid m.
\]
In particular, $p(w) \mid n$, and if both $a$ and $b$ are periods of $w$, then so is $\gcd(a, b)$. Moreover, cyclic rotation preserves the minimal period: $p(\rho^r(w)) = p(w)$ for all $r \in \mathbb{N}$.
\end{theorem}

\begin{proof}
If $m = p(w) q$, repeated application of $\rho^{p(w)}(w) = w$ yields $\rho^m(w) = w$. Conversely, suppose $\rho^m(w) = w$, and write $m = r + p(w) q$ with $0 \le r < p(w)$. Then $\rho^r(w) = \rho^r(\rho^{p(w)q}(w)) = \rho^m(w) = w$. If $r > 0$, minimality of $p(w)$ forces $p(w) \le r$, a contradiction. Thus $r = 0$, so $p(w) \mid m$. Applying this to $m = n$ gives $p(w) \mid n$. For two periods $a, b$, we have $p(w) \mid a$ and $p(w) \mid b$, hence $p(w) \mid \gcd(a, b)$, so $\rho^{\gcd(a,b)}(w) = w$. Finally, injectivity and commutativity of $\rho$ give $\rho^m(\rho^r(w)) = \rho^r(w) \iff \rho^m(w) = w$, so $p(\rho^r(w)) = p(w)$.
\end{proof}

\begin{theorem}[Exact orbit-size theorem]
\label{thm:orbit-size}
For any word $w$ of positive length $n$, the list $\mathcal{O}(w) = [\rho^0(w), \rho^1(w), \dots, \rho^{p(w)-1}(w)]$ is duplicate-free, has exact length $p(w)$, and satisfies $u \in \mathcal{O}(w) \iff \exists r \in \mathbb{N},\; \rho^r(w) = u$.
\end{theorem}

\begin{proof}
If $0 \le r_1 < r_2 < p(w)$ satisfied $\rho^{r_1}(w) = \rho^{r_2}(w)$, injectivity of $\rho^{r_1}$ would yield $\rho^{r_2 - r_1}(w) = w$, so $p(w) \mid (r_2 - r_1)$ by Theorem~\ref{thm:period-dvd}, contradicting $0 < r_2 - r_1 < p(w)$. Hence $\mathcal{O}(w)$ has no duplicates and length $p(w)$. For any $r \in \mathbb{N}$, writing $r = (r \bmod p(w)) + p(w) \lfloor r / p(w) \rfloor$ gives $\rho^r(w) = \rho^{r \bmod p(w)}(w) \in \mathcal{O}(w)$.
\end{proof}

\section{Primitive Words, Necklaces, and Lyndon Words}

We equip $\Sigma_k^n$ with the strict lexicographic order $<_{\mathrm{lex}}$: $u <_{\mathrm{lex}} v$ iff there exists $i \in \mathrm{Fin}\,n$ such that $u(j) = v(j)$ for all $j < i$ and $u(i) < v(i)$. We prove that $<_{\mathrm{lex}}$ is decidable, irreflexive, asymmetric, transitive, and trichotomous.

\begin{definition}
Let $w : \mathrm{Fin}\,n \to \mathrm{Fin}\,k$.
\begin{enumerate}
  \item $w$ is \emph{primitive} if $n \ge 1$ and $p(w) = n$.
  \item Two words $u, v$ are \emph{necklace-equivalent} ($u \sim v$) if $\rho^r(u) = v$ for some $r \in \mathbb{N}$. This is an equivalence relation on $\Sigma_k^n$; its equivalence classes are \emph{necklaces}.
  \item $w$ is a \emph{canonical necklace representative} if $n \ge 1$ and $\rho^r(w) \not<_{\mathrm{lex}} w$ for all $0 \le r < n$ (equivalently, for all $r \in \mathbb{N}$).
  \item $w$ is a \emph{Lyndon word} if $n \ge 1$ and $w <_{\mathrm{lex}} \rho^r(w)$ for all $0 < r < n$.
\end{enumerate}
\end{definition}

\begin{theorem}[Lyndon characterization and primitive-necklace bijection]
\label{thm:lyndon-bij}
Let $w : \mathrm{Fin}\,n \to \mathrm{Fin}\,k$.
\begin{enumerate}
  \item $w$ is a Lyndon word if and only if $w$ is both a canonical necklace representative and primitive.
  \item Every rotation orbit of positive length contains a \emph{unique} canonical necklace representative.
  \item Every primitive rotation orbit contains a \emph{unique} Lyndon word.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) If $w$ is Lyndon, asymmetry and irreflexivity of $<_{\mathrm{lex}}$ immediately give $\rho^r(w) \not<_{\mathrm{lex}} w$ for all $r < n$. If $p(w) < n$, then $w <_{\mathrm{lex}} \rho^{p(w)}(w) = w$, a contradiction; hence $p(w) = n$. Conversely, if $w$ is canonical and primitive, then for any $0 < r < n$, trichotomy compares $w$ and $\rho^r(w)$; equality is impossible since $p(w) = n \nmid r$, and $\rho^r(w) <_{\mathrm{lex}} w$ contradicts canonicity, leaving $w <_{\mathrm{lex}} \rho^r(w)$.

(2) Since $\mathcal{O}(w)$ is finite, nonempty, and totally ordered by $<_{\mathrm{lex}}$, it contains a minimum element $u$, which is canonical. Any two canonical elements $u, v$ in the same orbit satisfy $u \not<_{\mathrm{lex}} v$ and $v \not<_{\mathrm{lex}} u$, so $u = v$ by trichotomy.

(3) Since $p$ is invariant under rotation, every word in a primitive orbit is primitive. Applying (2) and (1) gives a unique Lyndon word in that orbit.
\end{proof}

Let $L_k(n)$ denote the exact number of Lyndon words of length $n$ over $\mathrm{Fin}\,k$, and $N_k(n)$ the exact number of canonical necklaces of length $n$ over $\mathrm{Fin}\,k$. By Theorem~\ref{thm:lyndon-bij}, the filtered list of primitive canonical necklaces is \emph{literally equal} to the list of Lyndon words (\texttt{primitive\_necklaces\_eq\_lyndonWords}).

\section{Cycle-Length Partition and Necklace--Lyndon Identities}

For any positive divisor $d \mid n$, define the periodic repetition map $\mathrm{rep}_{d,n}(u)(i) = u(i \bmod d)$ from $\Sigma_k^d$ to $\Sigma_k^n$, and the prefix map $\mathrm{pre}_{d,n}(w)(i) = w(i)$ from $\Sigma_k^n$ to $\Sigma_k^d$.

\begin{lemma}[Minimal-period preservation]
\label{lem:rep-pre}
For positive integers $d \mid n$, the maps $\mathrm{pre}_{d,n}$ and $\mathrm{rep}_{d,n}$ restrict to mutually inverse bijections between:
\begin{enumerate}
  \item words of length $n$ with minimal period $d$ and primitive words of length $d$;
  \item canonical necklaces of length $n$ with minimal period $d$ and Lyndon words of length $d$;
  \item words of length $n$ fixed by $\rho^d$ and all words in $\Sigma_k^d$.
\end{enumerate}
\end{lemma}

\begin{theorem}[Cycle-length partition identity]
\label{thm:partition}
For all $k \ge 0$ and $n \ge 1$, the number of primitive words of length $n$ is exactly $n \, L_k(n)$, the number of words of length $n$ with minimal period $d \mid n$ is exactly $d \, L_k(d)$, and
\[
  \sum_{d \mid n} d \, L_k(d) = k^n.
\]
Moreover, the total number of necklaces decomposes as
\[
  N_k(n) = \sum_{d \mid n} L_k(d).
\]
\end{theorem}

\begin{proof}
Mapping each primitive word $w \in \Sigma_k^n$ to its unique canonical orbit representative $\mathrm{can}(w)$ fibers the primitive words over the Lyndon words of length $n$. By Theorem~\ref{thm:orbit-size}, every fiber is an orbit of exact cardinality $n$, giving $n \, L_k(n)$ primitive words. By Theorem~\ref{thm:period-dvd}, every word in $\Sigma_k^n$ has a unique minimal period $d \mid n$. Applying Lemma~\ref{lem:rep-pre}(1) counts the words with minimal period $d$ as $d \, L_k(d)$; summing over all positive divisors $d \mid n$ yields $k^n$. Applying Lemma~\ref{lem:rep-pre}(2) to the canonical necklaces similarly yields $N_k(n) = \sum_{d \mid n} L_k(d)$.
\end{proof}

\section{M\"obius Inversion and the Moreau--Witt Formula}

We define the least prime factor $\mathrm{lpf}(n)$ for $n \ge 2$ as the least divisor $d \ge 2$ of $n$, and define the M\"obius function $\mu : \mathbb{N} \to \mathbb{Z}$ recursively by $\mu(0) = 0$, $\mu(1) = 1$, and for $n \ge 2$ with $p = \mathrm{lpf}(n)$ and $q = n / p$,
\[
  \mu(n) = \begin{cases}
    0 & \text{if } p \mid q, \\
    -\mu(q) & \text{otherwise.}
  \end{cases}
\]
We prove directly from this definition that $\mu$ is multiplicative on coprime pairs ($\gcd(a, b) = 1 \implies \mu(ab) = \mu(a)\mu(b)$), that $\mu(p) = -1$ for primes $p$, and that $\sum_{d \mid n} \mu(d) = [n = 1]$ for all $n \ge 1$.

\begin{theorem}[General M\"obius inversion]
\label{thm:mobius-inv}
Let $f, g : \mathbb{N} \to \mathbb{Z}$. If $g(n) = \sum_{d \mid n} f(d)$ for all $n \ge 1$, then for all $n \ge 1$,
\[
  f(n) = \sum_{d \mid n} \mu(n / d) \, g(d).
\]
\end{theorem}

\begin{proof}
Expanding $g(d)$ and swapping the order of summation via the bijection $(d, e) \mapsto (e, d / e)$ between $\{(d, e) : e \mid d \mid n\}$ and $\{(e, c) : e \mid n,\; c \mid n / e\}$ gives
\[
  \sum_{d \mid n} \mu(n / d) \, g(d)
  = \sum_{e \mid n} f(e) \sum_{c \mid n / e} \mu\bigl((n / e) / c\bigr)
  = \sum_{e \mid n} f(e) \sum_{c \mid n / e} \mu(c)
  = \sum_{e \mid n} f(e) \, [n / e = 1]
  = f(n). \qedhere
\]
\end{proof}

\begin{theorem}[Moreau--Witt Lyndon counting formula]
\label{thm:moreau-witt}
For all $k \ge 0$ and $n \ge 1$,
\[
  n \, L_k(n) = \sum_{d \mid n} \mu(n / d) \, k^d.
\]
In particular, $n \mid \sum_{d \mid n} \mu(n / d) \, k^d$.
\end{theorem}

\begin{proof}
Apply Theorem~\ref{thm:mobius-inv} to $f(d) = d \, L_k(d)$ and $g(d) = k^d$, whose hypothesis holds by Theorem~\ref{thm:partition}.
\end{proof}

\section{Euler's Totient and the Burnside Necklace Formula}

Define Euler's totient function $\varphi(n) = |\{r \in \{0, \dots, n - 1\} : \gcd(r, n) = 1\}|$.

\begin{theorem}[Burnside--MacMahon necklace formula]
\label{thm:burnside}
For all $k \ge 0$ and $n \ge 1$,
\[
  n \, N_k(n) = \sum_{d \mid n} \varphi(n / d) \, k^d.
\]
\end{theorem}

\begin{proof}
We double-count the pairs $(r, w) \in \{0, \dots, n - 1\} \times \Sigma_k^n$ satisfying $\rho^r(w) = w$.

\emph{Summing over $r$.} By Theorem~\ref{thm:period-dvd}, $p(w) \mid n$, so $p(w) \mid r \iff p(w) \mid \gcd(r, n)$, hence $\rho^r(w) = w \iff \rho^{\gcd(r, n)}(w) = w$. By Lemma~\ref{lem:rep-pre}(3), for each $d = \gcd(r, n) \mid n$, there are exactly $k^d$ words fixed by $\rho^d$. Since the map $r \mapsto r / d$ bijects $\{r < n : \gcd(r, n) = d\}$ onto $\{s < n / d : \gcd(s, n / d) = 1\}$, there are $\varphi(n / d)$ values of $r$ with $\gcd(r, n) = d$. Thus the total number of fixed pairs is $\sum_{d \mid n} \varphi(n / d) \, k^d$.

\emph{Summing over $w$.} For a word $w$ of minimal period $d \mid n$, the values $r < n$ satisfying $\rho^r(w) = w$ are precisely the multiples of $d$ in $\{0, \dots, n - 1\}$, of which there are $n / d$. Grouping words by their minimal period $d \mid n$ and applying Theorem~\ref{thm:partition} yields
\[
  \sum_{d \mid n} \bigl(d \, L_k(d)\bigr) (n / d)
  = n \sum_{d \mid n} L_k(d)
  = n \, N_k(n). \qedhere
\]
\end{proof}

\section{Worked Examples}

The computable definitions in \texttt{Paper13.lean} allow direct evaluation in Lean~4 via \texttt{\#eval}. Table~\ref{tab:examples} records the exact values computed for $k = 2$ ($1 \le n \le 6$) and $k = 3$ ($1 \le n \le 4$), alongside the arithmetic functions $\mu$ and $\varphi$ verified for $1 \le n \le 10$:
\[
  \mu(1\dots 10) = (1, -1, -1, 0, -1, 1, -1, 0, 0, 1), \qquad
  \varphi(1\dots 10) = (1, 1, 2, 2, 4, 2, 6, 4, 6, 4).
\]

\begin{table}[ht]
\centering
\caption{Exact Lyndon word counts $L_k(n)$ and necklace counts $N_k(n)$ evaluated directly via \texttt{\#eval} in Lean~4.37.1, checking all three identities simultaneously.}
\label{tab:examples}
\begin{tabular}{ccccccc}
\toprule
$k$ & $n$ & $L_k(n)$ & $N_k(n)$ & $\sum_{d\mid n} d L_k(d) = k^n$ & $\sum_{d\mid n}\mu(n/d)k^d = n L_k(n)$ & $\sum_{d\mid n}\varphi(n/d)k^d = n N_k(n)$ \\
\midrule
2 & 1 & 2 & 2 & 2 & 2 & 2 \\
2 & 2 & 1 & 3 & 4 & 2 & 6 \\
2 & 3 & 2 & 4 & 8 & 6 & 12 \\
2 & 4 & 3 & 6 & 16 & 12 & 24 \\
2 & 5 & 6 & 8 & 32 & 30 & 40 \\
2 & 6 & 9 & 14 & 64 & 54 & 84 \\
\midrule
3 & 1 & 3 & 3 & 3 & 3 & 3 \\
3 & 2 & 3 & 6 & 9 & 6 & 12 \\
3 & 3 & 8 & 11 & 27 & 24 & 33 \\
3 & 4 & 18 & 24 & 81 & 72 & 96 \\
\bottomrule
\end{tabular}
\end{table}

\section{Formal Verification}

All results were formalized in a single self-contained Lean~4.37.1 file (\texttt{anc/Paper13.lean}, namespace \texttt{HexagonPapers.Paper13}) with zero external imports, zero \texttt{sorry}, zero \texttt{admit}, and zero \texttt{native\_decide}. Table~\ref{tab:lean-audit} lists the principal verified theorems and their axiom dependencies as reported by \texttt{\#print axioms}.

\begin{table}[ht]
\centering
\caption{Verified theorems in \texttt{HexagonPapers.Paper13} and their Lean~4 axiom audit.}
\label{tab:lean-audit}
\begin{tabular}{lll}
\toprule
Lean theorem name & Paper reference & Axioms used \\
\midrule
\texttt{rotPow\_eq\_self\_iff\_dvd} & Theorem~\ref{thm:period-dvd} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{minPeriod\_dvd\_length} & Theorem~\ref{thm:period-dvd} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{rotPow\_gcd} & Theorem~\ref{thm:period-dvd} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{orbitList\_length} & Theorem~\ref{thm:orbit-size} & \texttt{propext} \\
\texttt{orbitList\_nodup} & Theorem~\ref{thm:orbit-size} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{isLyndon\_iff\_canonical\_and\_primitive} & Theorem~\ref{thm:lyndon-bij}(1) & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{exists\_unique\_canonical\_in\_orbit} & Theorem~\ref{thm:lyndon-bij}(2) & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{exists\_unique\_lyndon\_in\_primitive\_orbit} & Theorem~\ref{thm:lyndon-bij}(3) & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{primitive\_necklaces\_eq\_lyndonWords} & Section~3 & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{count\_primitive\_eq\_mul\_L} & Theorem~\ref{thm:partition} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{count\_minPeriod\_eq\_mul\_L} & Theorem~\ref{thm:partition} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{cycle\_length\_partition\_identity} & Theorem~\ref{thm:partition} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{necklace\_eq\_sum\_lyndon} & Theorem~\ref{thm:partition} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{mobius\_divisor\_sum} & Section~5 & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{mobius\_inversion} & Theorem~\ref{thm:mobius-inv} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{mobius\_lyndon\_identity} & Theorem~\ref{thm:moreau-witt} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{dvd\_mobius\_sum} & Theorem~\ref{thm:moreau-witt} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{burnside\_necklace\_identity} & Theorem~\ref{thm:burnside} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\end{table}

\end{document}